\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}

\allowdisplaybreaks[1]
\newtheorem{introcorollary}[introtheorem]{Corollary}
\title[Two sheets and central binomial cubes]{A two-sheet congruence for truncated periods and the moments of central binomial cubes at 16 and 256}
\date{December 28, 2026}
\hypersetup{pdftitle={A two-sheet congruence for truncated periods and the moments of central binomial cubes at 16 and 256},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
We eliminate the modular Frobenius parameter from the two branches of a quadratic change of variable. The result is a rational function congruence modulo the cube of every odd prime. At a common double zero the constant term of a Laurent expansion determines a linear combination of two quadratic moments modulo the square of the prime. We combine this calculation with the supersingular reciprocity theorem of a companion paper and a quartic evaluation of Zhi-Hong Sun. This gives the inert parts of Sun's reciprocal and polynomial moment formulas for central binomial cubes at bases 16 and 256. We give the split formulas as consequences of earlier work and keep track of the different summation limits in the original statements.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Two reciprocal parameters in a binomial sum need not give reciprocal
values. For example, at a double zero modulo a prime, information about
the second derivative can survive when the value and first derivative
both vanish. This is the situation in two families of conjectures of
Zhi-Hong Sun. The reciprocal sums in \cite[Conjectures 2.9 and 2.10]{first}
were refined in \cite[Conjectures 5.9 and 5.10, pp.~2750--2751]{journal}.
The quadratic and cubic sums occur in \cite[Conjectures 2.9 and 2.10]{poly}.
There are thus two versions of the reciprocal questions and a separate
pair of polynomial questions.

For an odd prime $p$ set $h=(p-1)/2$, $e=(-1)^h$, and define
\[
 a_k=\frac{\binom{2k}{k}^3}{64^k},\qquad
 b_k=\frac{(4k)!}{256^k(k!)^4},\qquad
 S(z)=\sum_{k=0}^{p-1}a_k z^k,\qquad
 P(x)=\sum_{k=0}^{p-1}b_k x^k .
\]
The quotient map in the next theorem takes the same value at $z$ and
$z^{-1}$. Its modular interpretation permits us to compare the two
preimages before imposing any restriction on the residue of the prime.

\begin{introtheorem}[Elimination on the two sheets]\label{elim}
For every odd prime $p$, set $x=-4z/(1-z)^2$. In
$\mathbb Z_{(p)}[z,z^{-1},(1-z)^{-1}]$ one has
\begin{equation}\label{main}
 (1-z)S(z)^2 S(1/z)^2
 \equiv \big(S(1/z)^2-zS(z)^2\big)P(x)^2\pmod{p^3}.
\end{equation}
\end{introtheorem}
The proof is in Section~\ref{elimproof}. We will use the polynomial
form of \eqref{main} because the two period values can vanish together.
The modulus cannot be increased to $p^4$ uniformly. For $p=5$,
$z=2$ and $x=-8$, direct evaluation gives
$(S(2),S(1/2),P(-8))\equiv(354,611,124)\bmod625$.
The left side minus the right side of \eqref{main} is then $125$
modulo $625$.

For the numerical statements let $p>3$. Define the weighted sums
using the following notation. With $w_k=a_k z^k$ put
\begin{align*}
 K(z)&=\sum_{k<p} k w_k,&
 M(z)&=\sum_{k<p} k^2 w_k,& J(z)&=\sum_{k<p} k^3 w_k,\\
 C(z)&=\sum_{k=0}^h\frac{w_k}{k+1},&
 D(z)&=\sum_{k<p}\frac{w_k}{(k+1)^2},&
 T_j(z)&=\sum_{k<p}\frac{w_k}{(2k-1)^j}\quad(1\le j\le3).
\end{align*}
All sums start at zero. Write $T=T_1$. Terms are cancelled in
$\mathbb Q$ before reduction. For $h<k<p$, $p$ divides $\binom{2k}k$
exactly once by the factorial formula. Thus the term at $k=h+1$ is
integral even for $T_3$, and the term at $k=p-1$ in $D$ has valuation
one for unit $z$. We take
\[
 L_A=L(4),\qquad L_B=eL(1/4)
\]
for each sum $L$, including $S$. These correspond to bases $16$ and
$256$. Following \cite[(5.3)]{journal}, let
\[
 Q=R_3(p)=\left(1+2p+\frac43(2^{p-1}-1)-\frac32(3^{p-1}-1)\right)
 \binom h{\lfloor p/6\rfloor}^{\!2}.
\]
We call $p$ inert or split according as $p\equiv2$ or $1\bmod 3$,
referring to $\mathbb Q(\sqrt{-3})$.

\begin{introtheorem}[Inert primes]\label{inert}
If $p>3$ is inert, the following congruences hold modulo $p^2$.
\[
\renewcommand{\arraystretch}{1.22}
\begin{array}{c|cc}
 L& L_A& L_B\\\hline
 M&-2Q/9-p/3&-2Q/9\\
 J&4Q/9+p/3&-Q/9+p/24\\
 C&-4Q/3-2p/3&16Q/3+2p/3\\
 D&-8Q-3p&32Q-ep\\
 T_1&-8Q/3+2p/3&2Q/3-p/6\\
 T_2&8Q&-2Q+p/4\\
 T_3&-16Q-2p&4Q-p/4
\end{array}
\]
The first reciprocal moments with odd denominator also satisfy
\begin{equation}\label{recip}
 T_A+4T_B\equiv0\pmod{p^3}.
\end{equation}
\end{introtheorem}
Section~\ref{local} derives the independent linear combination supplied
by the two sheets. Section~\ref{iin} combines it with \eqref{recip}.
In particular, this proof uses the companion theorem specified below.

\begin{introcorollary}[Split primes]\label{split}
Let $p>3$ be split. Write $p=x_0^2+3y_0^2$ and put
$X=x_0^2$, $Y=y_0^2$, $W=p^2/X$. The following table holds modulo
$p^3$ except in row $D$, which holds modulo $p^2$.
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{c|cc}
 L& L_A& L_B\\\hline
 M&(4X-5p)/9+W/36& X/9-p/18-W/72\\
 J&(-2X+4p)/9-7W/72&X/18+p/72-W/144\\
 C&-16Y+2p&-8Y+2p\\
 D&-24Y+p&16X-(8+e)p\\
 T_1&4Y-p^2/(4Y)&8Y-3p/2-p^2/(16Y)\\
 T_2&-12Y+2p+3p^2/(4Y)&2X-3p/4-3W/16\\
 T_3&-12Y-5p^2/(4Y)&-X+p/4+3W/16
\end{array}
\]
\end{introcorollary}
See Section~\ref{ss}. Both $X,Y$ are units at $p$, since the norm
equation gives $0<X,Y<p$. We use the classical representation of
primes in this class as in \cite[Theorem 1.2]{sy}.

\subsection{Scope and attribution}
Sun and Ye \cite[Theorem 1.2]{sy} give the split values of both
unweighted sums. The affine weights come from Guillera and Zudilin
\cite[(1)]{gz} and Long \cite[Theorem 3]{long}. Sun
\cite[Theorem 2.9 and (2.20)]{sun22} supplies the quartic values at
$-144$. Yuqi Liu \cite[Theorems 1.1--1.3]{liu} gives the split
half-length reciprocal powers one through three at $16$.
Sun \cite[Section 3, especially Theorem 3.3]{sun26} gives the split
formulas at $256$ and records Liu's contribution in the version
cited here. In particular, the split branch and the reductions from
a few moments are applications of earlier results. Compare also
\cite[Lemma 6.1 and Section 8.1]{prior}, where the inert second
moments modulo $p$ and the unweighted third digits were obtained at
these parameters.

Our use of the modular congruence of Beukers
\cite[Theorem 1.13]{beuk} gives \eqref{main}. Its expansion retains
one more digit of a linear combination of the inert quadratic moments.
The other combination comes from the supersingular reciprocity
theorem \cite[Theorem A]{comp}, a companion preprint. Formula
\eqref{recip} itself is a specialization of that theorem.
We make no priority claim for it here. The dependence on the companion
argument is confined to the inert case.

\section{Proof strategy and dependencies}
The reciprocal identity \eqref{recip} supplies a difference of quadratic
moments. To obtain a second equation we use the base $-144$, at which
the quartic value is known, and compare both inverse branches with it.
The moduli at the endpoints are handled before substitution.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 every node/.style={draw,rounded corners=1pt,align=center,font=\small,inner sep=4pt},
 ext/.style={dashed,draw=citeblue},
 key/.style={thick,fill=black!6}]
\node[ext] (b) at (-4.3,0) {Beukers \cite{beuk}\\two mirror maps};
\node[key] (a) at (-4.3,-1.35) {Theorem~\ref{elim}\\elimination};
\node[ext] (s) at (0,0) {Affine weights \cite{gz,long}\\quartic values \cite{sun22}};
\node (j) at (0,-1.35) {Lemma~\ref{initial}\\initial values};
\node (m) at (-2.3,-2.8) {Proposition~\ref{jet}\\local coefficients};
\node[ext] (r) at (-4.65,-4.3) {Reciprocity \cite{comp}\\at $z=4$};
\node (t) at (1.1,-4.3) {Lemma~\ref{diff}\\finite differences};
\node[ext] (p) at (4.6,-1.35) {Split values\\\cite{sy,gz,long,liu,sun26}};
\node[key] (i) at (-2.3,-5.9) {Theorem~\ref{inert}\\inert table};
\node[key] (c) at (4.6,-5.9) {Corollary~\ref{split}\\split table};
\draw[->] (b)--(a); \draw[->] (s)--(j); \draw[->] (a)--(j);
\draw[->] (a)--(m); \draw[->] (j)--(m);
\draw[->] (t)--(j); \draw[->] (m)--(i);
\draw[->] (t)--(i); \draw[->] (r)--(i);
\draw[->] (p)--(c); \draw[->] (t)--(c);
\end{tikzpicture}
\end{center}
Dashed nodes are cited results, thin solid nodes are intermediate
arguments, and heavy nodes are the statements in the introduction.
The finite differences are used both at the initial quartic point
and at the two central points.

\section{Eliminating the Frobenius parameter}\label{elimproof}
We prove Theorem~\ref{elim} in a generic coordinate. Only the cleared
identity will subsequently be expanded at a double zero.

\subsection{The quadratic change}
Let $F(z)$ and $G(x)$ be the power series with coefficients $a_k$ and
$b_k$ respectively, now summed to infinity. We first check
\begin{equation}\label{quad}
 G\left(\frac{-4z}{(1-z)^2}\right)=(1-z)^{1/2}F(z).
\end{equation}
All roots of series at zero have constant term one. For
$d=2,4$ write $\sigma_d=(d-1)/d^2$,
$A(t)=t/(2(1-t))$, $B_d(t)=\sigma_d t/(4(1-t))$ and
$\theta_t=t\,d/dt$. Let $u_d$ be the regular solution of
\[
 \theta_t^2 u_d=A(t)\theta_t u_d+B_d(t)u_d,\qquad u_d(0)=1.
\]
The coefficient of each positive degree is uniquely fixed by the
preceding coefficients. Applying $\theta_t$ three times to $u_d^2$
and using the equation gives
\[
 \theta_t^3(u_d^2)=3A\theta_t^2(u_d^2)
 +(\theta_t A-2A^2+4B_d)\theta_t(u_d^2)
 +(2\theta_t B_d-4AB_d)u_d^2 .
\]
After multiplication by $1-t$ the three coefficients on the right
are $3t/2$, $(\sigma_d+1/2)t$ and $\sigma_d t/2$. Hence the coefficient
ratio from degree $k$ to $k+1$ is
$(k+1/2)(k^2+k+\sigma_d)/(k+1)^3$. This identifies $u_2^2=F$ and
$u_4^2=G$ by the factorial formulas.

Put $r=(1+z)/(1-z)$ and $\ell=-z/(4(1-z))$, the logarithmic
derivatives of $x$ and $(1-z)^{1/4}$ with respect to $z$.
Substitution gives
\begin{align*}
 A(z)+2\ell&=0=\frac{\theta_z r}{r}+r A(x),\\
 B_2(z)+\theta_z\ell+\ell^2
 &=\frac{-3z}{16(1-z)^2}
 =\left(\frac{\theta_z r}{r}+r A(x)\right)\ell+r^2 B_4(x).
\end{align*}
These are exactly the coefficients of $\theta_z u_2$ and $u_2$
when testing $(1-z)^{1/4}u_2(z)$ in the equation for $u_4(x)$
with $\theta_x=r^{-1}\theta_z$. The constant term is one. Squaring
proves \eqref{quad}.

\subsection{The modular coordinate}
Let $q=\exp(2\pi i\tau)$ in the upper half-plane, and write
$\eta_m=q^{m/24}\prod_{n\ge1}(1-q^{mn})$. Put
\[
 H=(\eta_2/\eta_1)^{24},\qquad z=-64H,\qquad
 x=\frac{256H}{(1+64H)^2}.
\]
The two mirror maps in \cite[Appendix C, Sections 9.1--9.2]{beuk}
are $(\eta_1\eta_4/\eta_2^2)^{24}$ and $H/(1+64H)^2$.
At $-q$ the first equals $-H(q)$, since in its product the odd
indices contribute $\prod_{n\ \mathrm{odd}}(1+q^n)$ and the remaining
factor is $\prod_{n\ge1}(1+q^{2n})$. Multiplying by $64$ and $256$
gives our normalized variables. The levels are $4$ and $2$,
respectively. Both cases are included in
\cite[Remark 1.14(2)]{beuk}, and $p$ is odd, so $(-q)^p=-q^p$
and neither level is divisible by $p$.
Write $Z=z(q^p)$ and $X'=x(q^p)$. Theorem 1.13 of \cite{beuk} yields
\[
 S(z)\equiv F(z)/F(Z),\qquad P(x)\equiv G(x)/G(X')
 \pmod{p^3}
\]
at the cusp. The quotients are defined there by constant term one.
Since $X'=-4Z/(1-Z)^2$, squaring \eqref{quad} in these quotients gives
\begin{equation}\label{ratio}
 (1-Z)P(x)^2\equiv(1-z)S(z)^2\pmod{p^3}.
\end{equation}

\subsection{The inverse sheet}
We explain why \eqref{ratio} survives inversion of $z$ with
$Z$ replaced by $1/Z$. Mere inversion in a series at the cusp
would not justify the assertion.

The coordinate $U=1/H$ on $X_0(2)$ has a single simple pole at
infinity. Indeed $\eta_1^{24}/\eta_2^{24}$ is a modular function
of level two, has expansion $q^{-1}+O(1)$, and has no zeros or
poles in the upper half-plane. The eta transformation at
$\tau\mapsto-1/(2\tau)$ sends $U$ to $4096/U$, so the only other
cusp, zero, is a zero. The simple pole shows that $U$ is a coordinate.
The same involution sends $z$ to $1/z$.

For clarity, form the monic polynomial $\Phi(U,V)$ with roots
\[
 U(p\tau),\qquad U((\tau+j)/p),\quad 0\le j<p.
\]
The subgroups of order $p$ of $\mathbb C/(\mathbb Z+\mathbb Z\tau)$
are the lines in a two-dimensional vector space. Their quotients,
with the marked group of order two transported to the image, give
exactly these parameters. Indeed the superlattices are obtained by
adjoining $1/p$ or $(\tau+j)/p$, and scaling the first by $p$
preserves the marking of $1/2$ since $p$ is odd. The coefficients
are therefore invariant under $\Gamma_0(2)$. They are holomorphic
away from infinity, since the cusp zero maps to zero or $j/p$,
each equivalent to zero for this group. Consequently they are
polynomials in $U$. At infinity the root expansions have integral
coefficients in $\mathbb Z[\zeta_p]$ and powers of $q^{1/p}$.
Symmetry and translation eliminate fractional powers and Galois
invariance makes the coefficients integers. Successive subtraction of
powers of $U=q^{-1}+O(1)$ gives integral polynomial coefficients.
Reducing the root product at $1-\zeta_p$ gives
\[
 \Phi(U,V)\equiv (V-U^p)(V^p-U)\pmod p .
\]
In fact the last $p$ roots coalesce to $U(q^{1/p})$ and their
$p$-th powers reduce to $U(q)$.

Work modulo $p^3$ in $\mathcal R=\mathbb Z_{(p)}[z]_{(p)}$, with
residue field $\mathbb F_p(z)$. The simple root $U^p$ lifts uniquely
by successive corrections, since the derivative there reduces to
$U^{p^2}-U\ne0$ in this field. The cusp expansion of the lifted root
is $U(q^p)$ modulo $p^3$, by that same uniqueness in the Laurent
series ring modulo $p^3$. Thus $Z=-64/U(q^p)$ represents an element
of $\mathcal R/p^3$ reducing to $z^p$. The expansion map is injective
at this precision. Modulo $p$ this follows from the order one of $z(q)$,
and successively dividing a vanishing expansion by $p$ proves it for
the next two digits. Thus \eqref{ratio} holds in $\mathcal R/p^3$.

The order-two quotient commutes with every order-$p$ quotient:
both orders give the quotient by the sum of the two subgroups, and
the dual order-two marking is the image of the two-torsion in either
order. Hence the modular correspondence is invariant under simultaneous
Fricke inversion. More explicitly, replacing $U,V$ by $4096/U,4096/V$
in $\Phi$ and multiplying by $V^{p+1}$ gives a scalar multiple over
$\mathbb Q(U)$ of the original polynomial, by the root description.
The scalar is the constant coefficient of $\Phi(4096/U,V)$, a unit
in the generic ring by the reduced factorization. Uniqueness of the
root reducing to $(1/z)^p$ now gives $Z(1/z)=1/Z(z)$ modulo $p^3$.

Applying inversion to \eqref{ratio} and using $x(1/z)=x(z)$ yields
\[
 (1-1/Z)P(x)^2\equiv(1-1/z)S(1/z)^2\pmod{p^3}.
\]
Together the two equations give
$Z S(1/z)^2\equiv zS(z)^2$. Substitution into \eqref{ratio} after
multiplication by $S(1/z)^2$ gives \eqref{main}. Clearing powers of
$z$ and $1-z$ leaves a polynomial whose coefficients must all be
divisible by $p^3$ since it vanishes in $\mathcal R/p^3$.
This proves Theorem~\ref{elim}. We also record the unsquared reduction
from \eqref{quad} at the cusp,
\begin{equation}\label{sign}
 S(z)\equiv(1-z)^h P(x)\pmod p .
\end{equation}
Indeed $G(x)/G(X')$ divided by $F(z)/F(Z)$ has reduction
$(1-z)^{-h}$ with constant one. Both sides of \eqref{sign} are
rational functions with series regular at the cusp.

\section{Finite differences and initial values}\label{initialsection}
We need both the polynomial moments and the first reciprocal moment.
In the quartic case put $x_*=-16/9$ and denote by $S_0,K_0,M_0,J_0$
the sums of $b_k x_*^k$ times $1,k,k^2,k^3$ over $0\le k<p$.
Write $C_0$ for the corresponding sum with multiplier $1/(k+1)$
over $0\le k\le p-2$.

\begin{lemma}[Moment reductions]\label{diff}
For $p>3$ and any unit $z\in\Zp$, set $m=4/z$. In the central
case the following hold modulo $p^3$:
\begin{align}
 (z-1)M&\equiv z(C/8-K/2-S/4),\label{M}\\
 (z-1)J&\equiv -z(3M/2+3K/4+S/8),\label{J}\\
 T&\equiv4(z-1)M+(4z-2)K+(z-1)S,\label{T}\\
 T_2&\equiv(2z-2)K+(z-2)S-3T,\label{Ttwo}\\
 T_3&\equiv(z-1)S-3T-3T_2.\label{Tthree}
\end{align}
For the full square denominator we have
\begin{equation}\label{D}
 D\equiv(8-2m)K-4S+6C-p\pmod{p^2}.
\end{equation}
For the quartic moments one has, with $\sigma=3/16$,
\begin{align}
 (x_*-1)M_0&\equiv x_*(\sigma C_0/2-K_0/2-\sigma S_0),\label{M0}\\
 (x_*-1)J_0&\equiv-x_*(3M_0/2+(\sigma+1/2)K_0+\sigma S_0/2)
 \pmod{p^3}.\label{J0}
\end{align}
\end{lemma}
\begin{proof}
These reductions are related to those of Sun \cite[Lemmas 3.1--3.3]{sun26}
and \cite[Lemma 6.1]{prior}. We derive them to specify the cutoffs.
Use $w_k=a_k z^k$ or $b_k x_*^k$, writing $(t,s)=(z,1/4)$
or $(x_*,3/16)$, respectively. Then
\[
 (k+1)^3w_{k+1}=t(k+1/2)(k^2+k+s)w_k.
\]
Sum over $0\le k\le p-2$. The left side gives the cubic moment.
The right side contains the factors $k^3+3k^2/2+(s+1/2)k+s/2$.
In every polynomial moment we can add the index $p-1$ on the right
modulo $p^3$: in the quartic case $v_p((4p-4)!)=3$, and for the cube
the claim follows from $v_p\binom{2p-2}{p-1}=1$. This proves
\eqref{J} and \eqref{J0}. Dividing first by $k+1$ replaces that cubic by
\[
 k^2+k/2+s-s/(2(k+1)).
\]
In the central case the terms with $h<k\le p-2$ of the reciprocal
sum vanish modulo $p^3$. This gives \eqref{M} and \eqref{M0}.

For the cube divide instead by $(k+1)^2$. Since
\[
 (k+1/2)^3/(k+1)^2=k-1/2+3/(4(k+1))-1/(8(k+1)^2),
\]
the square-denominator sum through $p-2$ is
$(8-8/z)K-4S+6C$ modulo $p^3$. To restore its last term observe
\[
 p^{-1}\binom{2p-2}{p-1}
 =\frac{1}{p-1}\prod_{j=1}^{p-2}\frac{p+j}{j}\equiv-1\pmod p.
\]
Thus $a_{p-1}z^{p-1}/p^2\equiv-p\bmod p^2$, giving \eqref{D}.

Finally use $(2k)^3 w_k=z(2k-1)^3 w_{k-1}$ for $1\le k<p$.
Divide by $(2k-1)^j$, $j=1,2,3$. With $d=2k-1$ the left factors
are $d^2+3d+3+1/d$, $d+3+3/d+1/d^2$ and
$1+3/d+3/d^2+1/d^3$, all zero at $k=0$. On the right the three
shifted factors are $z(2k+1)^2,z(2k+1),z$. Their missing last terms
vanish modulo $p^3$. Summation yields \eqref{T}--\eqref{Tthree}.
This argument divides out the factors before reducing at $d=p$.
\end{proof}

\begin{lemma}[Values at inert primes]\label{initial}
Suppose $p>5$ and $p\equiv2\bmod3$. Modulo $p^2$ one has
\begin{align}
 S_0&\equiv S_A\equiv S_B\equiv0,&
 K_0&\equiv-p/5,& K_A&\equiv p/3,& K_B&\equiv p/6,\label{initial1}\\
 C_0&\equiv(4Q+2p)/3,&
 M_0&\equiv 2Q/25+13p/125.\label{initial2}
\end{align}
Moreover $M_A\equiv M_B\equiv-25M_0/9\ne0\bmod p$.
\end{lemma}
\begin{proof}
The quartic argument has $x_*/256=-1/144$, and
$(4k)!/(k!)^4=\binom{2k}k^2\binom{4k}{2k}$.
Sun \cite[(2.20), Theorem 2.9]{sun22} gives $S_0,K_0,C_0$ in these
normalizations. The exclusion of $5$ makes the linear denominator
invertible. For precision, in the inert calculation of $K_0$ on
p.~16 of that version, the prefactor $2/5$ preceding the case split
is to be retained. With $B=\binom{(p+1)/2}{(p+1)/6}$ its contribution
is $(2/5)(3p/(2B))(-B/3)=-p/5$, as in the theorem statement.
In the next calculation the left side is the reciprocal sum $C_0$
of the statement, without a numerator $k$. Inserting the stated
values in \eqref{M0} gives
\[
 M_0\equiv\frac{16}{25}
 \left(\frac{3}{32}\frac{4Q+2p}{3}+\frac p{10}\right)
 =\frac{2Q}{25}+\frac{13p}{125}.
\]

At $z=4,1/4$ both images $x$ are $x_*$. Equation \eqref{sign}
gives $S_A\equiv S_B\equiv0\bmod p$. To lift to $p^2$, define
$L_h(u)$ by the terminating series
\[
 L_h(u)=\sum_{j=0}^h\frac{(-h)_j(h+1)_j}{(j!)^2}
       \left(\frac{1-u}{2}\right)^j ,
 \qquad (a)_j=\prod_{i=0}^{j-1}(a+i).
\]
We have the terminating square identity
\[
 L_h(u)^2=\sum_{k=0}^h
 \frac{(1/2)_k(-h)_k(h+1)_k}{(k!)^3}(1-u^2)^k .
\]
Indeed the coefficient recurrence gives
$(1-u^2)L_h''-2uL_h'+h(h+1)L_h=0$.
With $t=1-u^2$ near $u=1$ the equation is the second-order
equation of Section~\ref{elimproof} with $\sigma_d$ replaced by
$-h(h+1)$. Its square therefore has the stated recurrence and
constant term, and the equality holds as a polynomial identity.
For $0\le j<h$, $(j-h)(j+h+1)=(j+1/2)^2-p^2/4$, so the right side
reduces to $S(t)$ modulo $p^2$. At either parameter $t$ a square
root of $1-t$ lies in an unramified extension, since $1-t$ is a
unit and $p$ is odd. Its $L_h$ value vanishes in the residue field,
so the square vanishes modulo $p^2$.

The all-prime congruences \cite[(1)]{gz} and
\cite[Theorem 3, equation (2)]{long} now give the claimed $K$ values:
\begin{equation}\label{linear}
 S_A+3K_A\equiv p,\qquad S_B+6K_B\equiv p\pmod{p^3}.
\end{equation}
For the latter the omitted upper half of the polynomial sum vanishes
modulo $p^3$, and the sign in Long's formula is cancelled by $e$.
In particular both first derivatives vanish modulo $p$.

Finally $\theta_z\log x=(1+z)/(1-z)$ has values $-5/3,5/3$
at the two points. In differentiating \eqref{sign} twice modulo
$p$, the terms involving $S_0,K_0$ vanish. The remaining factors
$(1-z)^h$ are $(-3/p)=-1$ and $(3/p)=-e$, respectively.
Thus both signed moments are $-25M_0/9\equiv-2Q/9\bmod p$.
The latter is a unit since $Q\equiv\binom h{\lfloor p/6\rfloor}^2$.
\end{proof}

\section{A local calculation at the double zero}\label{local}
It suffices to extract one coefficient of \eqref{main} modulo $p^2$.
We use a polynomial parameter to avoid any issue of convergence.
\begin{proposition}\label{jet}
For $p>5$ inert one has
\[
 M_A-4M_B\equiv\frac{25}{3}M_0-\frac65p\pmod{p^2}.
\]
\end{proposition}
\begin{proof}
Work over $R=\mathbb Z/p^2\mathbb Z$. Set
\[
 z=4(1+v+v^2/2+v^3/6),\quad x=-4z/(1-z)^2,
\]
\[
 U=\frac{2S(z)}{v^2},\quad V=\frac{2eS(1/z)}{v^2},\quad
 W_0=-\frac{2P(x)}{v^2}.
\]
For each of $U,V,W_0$ the coefficient of $v^{-2}$ is zero by
Lemma~\ref{initial}. Write each series as $d/v+b+c v+O(v^2)$.
Here $d\in pR$ and all three $b$ have the same nonzero reduction
$m_0=-2Q/9\bmod p$. We compute
\begin{equation}\label{coeff}
\begin{array}{c|ccc}
 &d& b& c\bmod p\\\hline
 U&2p/3&M_A&-2m_0/3\\
 V&-p/3&M_B&-m_0/6\\
 W_0&-2p/3&I&0
\end{array}
\qquad I=-\frac{25M_0+8K_0}{9}.
\end{equation}
For $U,V$ the logarithmic increments of the arguments are
$v,-v$ through degree three. Hence $d$ is $2K_A,-2K_B$ and
$c$ is $J_A/3,-J_B/3$, respectively. Equation \eqref{J} gives
$J_A\equiv-2M_A$ and $J_B\equiv M_B/2$ modulo $p$.
For $W_0$ the first two derivatives of $\log(x/x_*)$ at zero are
$r=-5/3$ and $u=8/9$. Thus $d=-2rK_0$ and
$b=-(r^2M_0+uK_0)$. In degree three the contribution of $K_0$
is zero modulo $p$. The rest is
\[
 -\tfrac13(r^3J_0+3ru M_0)\equiv0\pmod p,
 \qquad J_0\equiv-24M_0/25\pmod p
\]
by \eqref{J0}, since $(-5/3)^3(-24/25)=40/9$ and $3ru=-40/9$.

Each series is invertible in $R((v))$. Indeed if $B=b+cv+O(v^2)$,
then $B$ is a unit in $R[[v]]$ and $d^2=0$, so
\[
 (B+d/v)^{-2}=B^{-2}-2d v^{-1}B^{-3}.
\]
Writing $[v^j]$ for coefficient extraction gives
\[
 [v^{-1}](B+d/v)^{-2}=-2d/b^3,\qquad
 [v^0](B+d/v)^{-2}=b^{-2}+6dc/b^4.
\]
All lower coefficients vanish. Hence we may divide \eqref{main} in
the Laurent ring to get
\[
 (1-z)W_0^{-2}=U^{-2}-zV^{-2}.
\]
Taking constant terms, and using any unit lift of $m_0$, gives
\begin{align*}
 -3I^{-2}-16p/(3m_0^3)
 &= M_A^{-2}-4M_B^{-2}\\
 &\quad+\left(-\frac83-\frac43-\frac83\right)p/m_0^3 .
\end{align*}
The three corrections on the right come from $6d_U c_U$,
$-24d_V c_V$ and $8d_V$ after division by the indicated unit powers.
Use $M_i^{-2}=I^{-2}-2(M_i-I)m_0^{-3}$ for $i=A,B$, valid because
$M_i-I\in pR$. Cancelling the common term gives
\[
 M_A-4M_B+3I=-2p/3.
\]
Substituting $I$ from \eqref{coeff} and $K_0=-p/5$ gives the
proposition. In particular no inverse of a vanishing period value
has been taken in $R$.
\end{proof}

\section{The inert formulas}\label{iin}
For $p>5$ the point $4$ satisfies $4\not\equiv0,1\bmod p$,
and Lemma~\ref{initial} gives $S(4)\equiv0\bmod p$. Theorem A
of the companion preprint \cite{comp} states that for $p\ge5$ and
a unit $z$ with $1-z$ a unit and $S(z)\equiv0\bmod p$ one has
\[
 T(z)+\leg{-z}zT(1/z)\equiv0\pmod{p^3}.
\]
At $4$ the Legendre symbol is $e$, giving \eqref{recip}. Reducing
this one digit and applying \eqref{T} gives
\[
 12M_A+14p/3+4(-3M_B-p/6)\equiv0\pmod{p^2},
 \qquad M_A-M_B\equiv-p/3 .
\]
By Proposition~\ref{jet} and \eqref{initial2},
\[
 M_A-4M_B\equiv(25/3)(2Q/25+13p/125)-6p/5
 =2Q/3-p/3\pmod{p^2}.
\]
Subtracting the last two equations and dividing by $-3$ yields
$M_B\equiv-2Q/9$, and hence $M_A\equiv-2Q/9-p/3$.

The rest of the calculation is linear. With $S_A=S_B=0$ in
$\mathbb Z/p^2\mathbb Z$, equations \eqref{M}--\eqref{D} yield
\[
\begin{array}{c|cc}
 & A & B\\\hline
 J&-2M_A-K_A & M_B/2+K_B/4\\
 C&6M_A+4K_A &-24M_B+4K_B\\
 D&6K_A+6C_A-p&-24K_B+6C_B-ep\\
 T&12M_A+14K_A&-3M_B-K_B\\
 T_2&6K_A-3T_A&-3K_B/2-3T_B
\end{array}
\]
Here and below $(T_j)_i$ denotes $T_j$ in column $i$.
Inserting the two $M$ values and $K_A=p/3$, $K_B=p/6$ gives
the entries of Theorem~\ref{inert} through $T_2$.
Finally $-3(T_i+(T_2)_i)$ gives $-16Q-2p$ and $4Q-p/4$.
The factor $e$ in $D_B$ multiplies the last summand before the
rest of the formula is expressed with signed moments.

For $p=5$ the factor $x_*-1$ vanishes modulo $5$.
Directly cubing $1,2,6,20,70$ and dividing by the indicated powers of
$16$ or $256$ and the weights gives $Q\equiv11\bmod25$ and
\[
\begin{array}{c|rrrrrrr}
 &M&J&C&D&T&T_2&T_3\\\hline
 A&7&1&7&22&24&13&14\\
 B&17&16&12&22&19&23&24
\end{array}\pmod{25}.
\]
For the comparison the individual $T$ values are $49,19\bmod125$,
so $49+4\cdot19=125$. This proves Theorem~\ref{inert}.

\section{The split formulas and the versions of the questions}\label{ss}
Suppose $p\equiv1\bmod3$ and use the notation of
Corollary~\ref{split}. Sun and Ye \cite[Theorem 1.2]{sy}, together with
\eqref{linear}, give, modulo $p^3$,
\[
 S_A\equiv S_B\equiv s=4X-2p-W/4,\qquad
 K_A\equiv k=(p-s)/3,\qquad K_B\equiv k/2.
\]
Here the upper halves of the unweighted sums vanish modulo $p^3$.
For $C_A,C_B$ use Liu \cite[Theorem 1.2]{liu} and Sun
\cite[Theorem 3.3]{sun26}, respectively. Both are sums through $h$.
We obtain
\[
 C_A\equiv-16Y+2p=(16X-10p)/3,\qquad
 C_B\equiv-8Y+2p=(8X-2p)/3.
\]
For an explicit substitution, \eqref{M} and \eqref{J} read
\begin{align*}
 M_A&\equiv C_A/6-2k/3-s/3,& M_B&\equiv-C_B/24+k/12+s/12,\\
 J_A&\equiv-2M_A-k-s/6,& J_B&\equiv M_B/2+k/8+s/24.
\end{align*}
Thus the pairs of coefficients of $W$ are $(1/36,-1/72)$ for $M$
and $(-7/72,-1/144)$ for $J$. The other coefficients give the first
two rows of Corollary~\ref{split}. The remaining substitutions are
\[
\begin{array}{c|cc}
 &A&B\\\hline
 D\bmod p^2&6k-4s+6C_A-p&-12k-4s+6C_B-ep\\
 T&12M_A+14k+3s&-3M_B-k/2-3s/4\\
 T_2&6k+2s-3T_A&-3k/4-7s/4-3T_B\\
 T_3&3s-3T_A-3(T_2)_A&-3s/4-3T_B-3(T_2)_B
\end{array}
\]
by Lemma~\ref{diff}. To see explicitly the change of denominator,
$p^2/Y\equiv-3W\bmod p^3$ since $3Y=p-X$.
In the last three rows the coefficients of $W$ are therefore
$(3/4,3/16)$, $(-9/4,-3/16)$ and $(15/4,3/16)$, respectively.
Using $3Y=p-X$ for the remaining terms gives the table and proves
Corollary~\ref{split}.

For example, at $p=7$ take $X=4$, $Y=1$. The two values of $C$
are $-2,6$ modulo $343$. The corresponding full sums with weight
$(k+1)^{-2}$ are $32,15$ modulo $49$. Omitting $k=p-1$ would give
$39,8$ because $e=-1$.

Rows $C,D,T_1,T_2,T_3$ together with \eqref{recip} are the journal
statements \cite[Conjectures 5.9--5.10]{journal}.
For \cite[Conjectures 2.9--2.10]{first} the full first reciprocal
sum through $p-1$ agrees with $C$ modulo $p^2$ because the final term has
valuation two and the other omitted terms have valuation at least
three. In the split case $-24Y+p=8X-7p$ and $-12Y+2p=4X-2p$,
which explains the older expressions. The last comparison still
uses $p^3$. The two polynomial rows are precisely
\cite[Conjectures 2.9--2.10]{poly}. The two editions of the reciprocal
results describe the same families with different precisions.

\section{Code and reproducibility}

The archive is available at Zenodo.
Reproducibility record: \href{https://doi.org/10.5281/zenodo.25738796}{10.5281/zenodo.25738796}.
The principal scripts in directory \texttt{02\_two\_sheets} are \texttt{check.py}.
The archive also includes the recorded outputs and SHA-256 manifest.
For the common GPU residue comparison, see \texttt{gpu/vector.cu},
\texttt{gpu/run.py} and \texttt{gpu/verify.py}. The latter independently
reproduces the CUDA result using exact binomial arithmetic. The recorded
table contains 3,088 rows over 193 primes, with 23,539 unpadded residues.
This computation provides finite consistency checks.

The accompanying Python script \texttt{check.py} uses integer binomial
coefficients and rational cancellation before modular inversion.
Run \texttt{python check.py 503} with assertions enabled.
The check with Python 3.12.16 compared all 1,692 signed moment
entries, including $S,K$, at 45 split and 49 inert primes. It checked
the comparison modulo $p^3$ at all 49 inert primes and
Proposition~\ref{jet} at the 48 in its domain. Separately it checked
\eqref{main} coefficient by coefficient for the 25 odd primes
through 101, multiplying by $z^{2h}(1-z)^{4(p-1)}$ after dropping
the cube terms divisible by $p^3$. These are finite consistency
tests on a CPU. None of the proofs extrapolates the checks.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted in reconstructing and revising the
proofs, comparing the source statements, writing the verification
program and preparing the manuscript. Independent human verification
of this version is pending. The companion preprint cited in the
inert argument has not been independently refereed.

\end{document}